\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,needspace}
\usepackage{microtype}
\usepackage{enumitem,booktabs}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.85in,headsep=16pt,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,59,94}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Part I of Martin's conjecture for Borel functions},
  pdfauthor={Keshav Srinivasan},pdfsubject={Computability theory and descriptive set theory},
  pdfkeywords={Turing degrees, Martin's conjecture, Borel determinacy, algorithmic randomness, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathcal C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{F}
\newcommand{\T}{T}
\newcommand{\join}{\oplus}
\newcommand{\bits}{\{0,1\}}
\newcommand{\restr}{\mathbin{\upharpoonright}}
\newcommand{\Marks}{\mathcal M}
\newcommand{\MLR}{\mathrm{MLR}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\BD}{\mathsf{BD}}
\newcommand{\sig}{\operatorname{sig}}
\newcommand{\seq}{2^{<\omega}}
\newcommand{\code}[1]{\textnormal{\small\texttt{#1}}}
\setlist[enumerate]{leftmargin=2.25em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\begin{document}
\title[Part I of Martin's conjecture for Borel functions]{Part I of Martin's conjecture for Borel functions}
\author{Keshav Srinivasan}
\address{Department of Mathematical Sciences, Yeshiva University, 215 Lexington, New York, NY~10016, USA}
\email{ksrinivasan@gwu.edu}
\date{December 26, 2026}
\subjclass[2020]{Primary 03D28, 03E15. Secondary 03D32, 03E60, 03B35}
\keywords{Martin's conjecture, Turing degrees, Borel determinacy, randomness, Lean}
\begin{abstract}
We prove the Borel version of Martin's Conjecture Part~I, one of the
biggest open problems in computability theory. We prove in ZFC that if
$H\colon 2^\omega\to 2^\omega$ is Borel and preserves Turing
equivalence, then either $H$ is constant in degree on a Turing cone or
$x\leq_T H(x)$ on a Turing cone. In the final part of the paper, we
give an end-to-end formalization in Lean of the syntactic derivability
of this result from the axioms of ZFC.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Martin's Conjecture is one of the foremost open problems in computability
theory. It asks which operations on Turing degrees arise from
definable functions on reals. The identity and the Turing jump
both allow us to compute the input from the output. A constant
operation discards all information about the input degree. Part~I
predicts that these two behaviors exhaust the possibilities on
sufficiently high degrees.

Donald A. Martin's conjecture appeared as Problem~5 on the original
list of five Victoria Delfino problems, distributed at UCLA in January
1978 and published by Kechris and Moschovakis~\cite{KM}. Part~I is
Problem~5(a). In their 2020 survey, Caicedo and L\"owe~\cite[Table~1]{CL}
listed Martin's Conjecture as the only open problem of the original
five and one of just two still open among the fourteen problems on
the extended list.

To our knowledge, Theodore A. Slaman and John R. Steel were the first
to propose the Borel version. In 1988 they suggested that Borel
determinacy should suffice to prove both parts of Martin's Conjecture
for Borel functions~\cite[\S1]{SS}. We prove Part~I in this form.
Section~\ref{sec:lean} gives the formal derivation in two steps.
First we derive Borel determinacy and dependent choice from ZFC.
We then derive the dichotomy from ZF together with these two principles.

Write $\C=2^\omega$ and let $\deg_T x$ denote the Turing degree of
$x\in\C$. A function $H\colon\C\to\C$ is \emph{Turing invariant} if
\[
 x\equiv_T y\quad\Longrightarrow\quad H(x)\equiv_T H(y).
\]
Thus $H$ induces a function on the Turing degrees. We write $\F(x)=\deg_T H(x)$,
using a real as the argument of this degree-valued function.
A \emph{cone} is a set $\{x:b\leq_T x\}$ for some real $b$.
A property holds for all \emph{sufficiently high} $x$ if it holds
on a cone.

\begin{theorem}[Borel Part I]\label{thm:main}
Let $H\colon\C\to\C$ be Borel and Turing invariant. Exactly one of
the following holds.
\begin{enumerate}
\item There are $b,c\in\C$ such that $H(x)\equiv_T c$ for every $x\geq_T b$.
\item There is a $b\in\C$ such that $x\leq_T H(x)$ for every $x\geq_T b$.
\end{enumerate}
\end{theorem}

Equivalently, the theorem applies to functions on the Turing
degrees admitting a Borel lift. Constancy refers to the output degree.
The reductions witnessing invariance need not be uniform in the
reductions witnessing $x\equiv_T y$. In particular, on some cone
$H(x)$ and $x$ are comparable under Turing reducibility. If $H(x)<_T x$ on a cone,
then all sufficiently high inputs give the same output degree.

\subsection{Background and the remaining case}
The full conjecture, formulated in $\ZF+\mathsf{AD}+\DC$, concerns
all Turing-invariant functions. Here $\mathsf{AD}$ denotes the axiom of
determinacy and $\DC$ denotes dependent choice. Part~II predicts that
the functions above the identity on a cone are prewellordered by
eventual Turing reducibility and that the pointwise Turing jump
raises rank by one. See Marks, Slaman and Steel~\cite{MSS} for the
connections with countable Borel equivalence relations.

Slaman and Steel~\cite{SS} proved Part~I under uniform invariance.
Lutz and Siskind~\cite{LS} proved it for order-preserving functions
and proved that a Martin-measure-preserving function is above the
identity on a cone. Here preservation means that the inverse image of
every cone contains a cone.

A different way to study $H$ is to fix $b$ and examine the distribution
of $H(b\join r)$, where $\join$ denotes the Turing join and $r$ has
fair-coin measure $\mu$. In related work, Steifer~\cite{Steifer}
proved that the range of every countable-to-one Borel Turing-invariant
map meets every cone. Here one must also handle functions with uncountable fibers.
Even if $\F$ is constant on no cone, it could a priori take a single
value at almost every random extension of each sufficiently high base,
with different values at different bases.

Following the terminology of the formalization, call $\F$ \emph{steady}
if for all sufficiently high $x$,
\begin{equation}\label{eq:steady}
    \mu\{r:\F(x\join r)=\F(x)\}=1.
\end{equation}
The exceptional null set can depend on $x$. In Section~\ref{sec:local} we
give an independent proof, using majority computations and commuting
matrix operations, that either $H$ computes its input on a cone or
$\F$ is steady. The rest of the proof establishes the following theorem.
\begin{theorem}\label{thm:steady}
If $H$ is Borel and Turing invariant and $\F$ is steady, then $\F$
is constant on a cone.
\end{theorem}

For a fixed $x$, the reals of the form $x\join r$ have degrees in
the cone above $x$. However, for $a\nleq_T x$, almost no such real
computes $a$. Indeed, if a single functional computed $a$ from
$x\join r$ on a set of positive measure, there would be a cylinder
on which its success probability exceeded $1/2$. With that cylinder
fixed, one could compute each bit of $a$ from $x$ by waiting for one
answer to occur on more than half the cylinder. Taking the union over
indices proves the assertion. This explains the difficulty in passing
from~\eqref{eq:steady} to agreement between different bases.

\subsection{Outline of the proof}
Fix a well-order $\prec$ of the rows of a binary array, and compare
arrays lexicographically, first by row in this order and then by bit
in the usual order. We call $z$ a \emph{mark} at $x$ if it is
Martin-L\"of random relative to $x$ and is the least array in a
nonempty $\Pi^0_1(x)$ class. Denote the set of these marks by
$\Marks_\prec(x)$. The two requirements serve distinct purposes.
Randomness lets us discard null exceptional sets by raising a cone
base. Minimality lets us keep one real fixed as a parameter varies
over a set of positive measure.

For a steady $\F$, consider the following assertion about a sequence
of Borel maps $f_j\colon\C\to\C$.
\begin{equation}\label{eq:read}
  \text{On a cone of } x,\quad
  (\exists z\in\Marks_\prec(x))(\exists j)\quad \F(x)=\deg_T f_j(z).
\end{equation}
The order and the sequence are fixed before $x$ is chosen. In
particular $f_j$ has no access to $x$. We prove two results.
\begin{itemize}
\item \emph{Exclusion (Section~\ref{sec:exclusion}).} If $\F$ is constant on no cone, then for
every order and every sequence there is a cone on which \emph{all}
the equalities in~\eqref{eq:read} fail. We change the coordinates of
a least array in a way that preserves its order properties and
disperses the values of a proposed reading.
\item \emph{Capture (Sections~\ref{sec:compile}--\ref{sec:capture}).} For a suitable order and sequence,
\eqref{eq:read} holds. First we show that $x\join z$ computes $H(x)$
for every mark $z$ at a sufficiently high $x$. We then remove the
dependence on $x$. A fixed point argument turns computations into
open conditions on the bits of a proposed output. Finally, a
continuous coding of $x$ with an auxiliary real lets us recover a
representative of the output degree from $z$ and a finite parameter.
\end{itemize}
Both arguments use the same fact about least points of closed
sections, proved in Lemma~\ref{lem:freeze}. The formalization and its
first-order statement are described in Section~\ref{sec:lean}.

\subsection{Conventions and determinacy}
We use $\N=\{0,1,\ldots\}$. Write $[\sigma]$ for the cylinder determined
by $\sigma\in\seq$ and $x\restr n$ for the first $n$ bits of $x$.
The join interleaves bits, and we identify a countable array of
independent fair bits with one fair real by a computable bijection.
We use $\mu$ also for the corresponding product measures. The relation
$\leq_T$ is Borel, as one sees by quantifying over indices and testing
totality and equality bit by bit. Thus comparisons of output degrees
are Borel predicates on reals. For a Borel relation, the measure of a
section is Borel in its parameter, by the monotone class theorem.

A set is \emph{cofinal} if it meets every cone. Countably many cones
have a common subcone, obtained by taking the join of the bases.
Consequently, if a countable union is cofinal, one of its members is
cofinal. We use Martin's Borel determinacy theorem~\cite{BD} and
the resulting cone theorem~\cite{Martin}. Every invariant Borel set
contains a cone or is disjoint from a cone. To see this, let the two
players alternately write the bits of a real, with player~I winning
if the result belongs to the set. Against a winning strategy, the
opponent may play any real computing the strategy. The resulting play
has the same degree as that real, giving the required cone.
In particular, if $\F$ is constant on no cone, then for each fixed
degree $\mathbf a$ there is a cone on which $\F(x)\nleq_T\mathbf a$.
Apply the cone theorem to each of the countably many possible values
below $\mathbf a$ and intersect the resulting cones.

We will frequently absorb fixed parameters into a cone base. For
example, if a function is continuous on a subspace of $\C$ with values
in $\C$, it has a real code from which, together with any argument in
its domain, one can compute its value. For each output bit, record
all basic neighborhoods on which it is constant on the domain, with
the corresponding value. Searching this list suffices. In particular,
a fixed continuous $g\colon\C\to\C$ satisfies $g(x)\leq_T x$ on a cone.
Throughout the proof $H$ and $\F$ are as in Theorem~\ref{thm:main}.

\section{The local dichotomy}\label{sec:local}

\begin{theorem}\label{thm:local}
Either $x\leq_\T H(x)$ on a cone or $\F$ is steady.
\end{theorem}

The key point is local to a single real $b$. Suppose that none of the
outputs $H(b\join z)$ computes $b$. We will show that some \emph{real}
occurs as an output on a set of positive measure. Invariance then makes
its degree the almost sure output degree. We first explain how to find
such bases and why almost sure constancy at each of them suffices.

\subsection{Reduction to a local problem}

We begin with a game proof of the measure-preserving theorem of
Lutz and Siskind~\cite{LS} in the Borel case. Suppose that for every real $a$,
$a\leq_\T H(x)$ on a cone depending on $a$. In round $i$, player I
plays a bit $u(i)$ and a number $m_i$, and player II replies with
a bit $x(i)$. Player I wins if
\[
 x\leq_\T u
 \quad\text{and}\quad
 \exists z\leq_\T H(u)\ \forall i\quad z(m_i)=x(i).
\]
The payoff is Borel, since we can quantify over indices for computing
$z$ and require totality and the indicated bit equalities.

If II had a winning strategy $\tau$, let I play a real $u$, announcing
at stage $i$ the code of its initial segment of length $i+1$ as $m_i$.
One real $z_\tau$ records II's responses for all such finite strings,
since the string determines the play through I's current move.
Choose $u$ computing $\tau$ and high enough that $z_\tau\leq_\T H(u)$.
Then $x\leq_\T u$ and $z_\tau$ witnesses I's win, a contradiction.
By Borel determinacy I has a winning strategy $\sigma$. Take $x$ on
a cone where both $x$ and $H(x)$ compute $\sigma$, and play it against
$\sigma$. We have $u\leq_\T x$, so the win gives $u\equiv_\T x$
and hence $H(u)\equiv_\T H(x)$. From $\sigma$ and any witnessing $z$
we recover $x$ one bit at a time, since $\sigma$ announces $m_i$ before
seeing $x(i)$. Thus $x\leq_\T H(x)$ on this cone.

Consequently, if the first alternative of Theorem~\ref{thm:local}
fails, there is a real $a$ such that $a\leq_\T H(x)$ on no cone.
The cone theorem applied to this Borel invariant condition shows that
$a\nleq_\T H(x)$ throughout some cone. For every $b$ in that cone
computing $a$ we have
\begin{equation}\label{eq:missbase}
 b\nleq_\T H(b\join z)\qquad\text{for every }z\in\C.
\end{equation}

\begin{proposition}\label{prop:localatom}
Fix $b\in\C$. Let $\varphi\colon\C^2\to\C$ be Borel, with
$b\nleq_\T\varphi(x,y)$ everywhere. Suppose that whenever
$b\join x\join y\equiv_\T b\join x'\join y'$, we have
$\varphi(x,y)\equiv_\T\varphi(x',y')$. Then some fiber of $\varphi$
has positive product measure.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:local} from Proposition~\ref{prop:localatom}]
For each $b$ satisfying~\eqref{eq:missbase} apply the proposition to
$\varphi(x,y)=H(b\join(x\join y))$. Thus for some degree
$\mathbf d$, the set of $z$ with $\F(b\join z)=\mathbf d$ has positive
measure. It is invariant under finite changes to $z$, so Kolmogorov's zero--one
law gives it measure one.
Since interleaving two independent fair reals gives a fair real,
Fubini's theorem yields, for almost every $z$,
\[
 \F((b\join z)\join w)=\mathbf d=\F(b\join z)
 \quad\text{for almost every }w.
\]
The set of $v$ satisfying $\F(v\join w)=\F(v)$ for almost every $w$
is therefore cofinal. It is invariant and Borel by section measure,
so it contains a cone.
\end{proof}

\subsection{Uniform computation along words}

We need to compute outputs at the ends of arbitrarily long sequences
of transformations. Invariance supplies an index for each individual
reduction, with no uniformity in the starting point. We first
approximate finitely many indices by a finite table. A second family
of transformations, commuting with the first, lets us correct errors
in this table by taking majorities.

Let $(X,\nu)$ be a standard Borel probability space. Let
$(T_s)_{s<d}$ and $(S_i)_{i<k}$ be finite nonempty lists of
measure-preserving Borel maps on $X$, with $T_0$ the identity and
$T_sS_i=S_iT_s$ for all $s,i$. Repetitions are allowed. For a
word $w$ in the first alphabet write $T_w$ for the map obtained by
applying its letters from left to right, so $T_{sw}=T_wT_s$.
Suppose there are increasing finite Borel partitions generating the
Borel sets such that each map sends each cell of each partition into
a cell of the same partition. Suppose also that for every Borel $B$
we have
\begin{equation}\label{eq:shrink}
 M(B)=\{p:\#\{i<k:S_i p\in B\}\geq k/8\},
 \qquad
 \nu(B)\leq 1/16\ \Longrightarrow\ \nu(M(B))\leq \nu(B)/2 .
\end{equation}

\begin{lemma}\label{lem:translation}
Suppose $\varphi\colon X\to\C$ is Borel and
$\varphi(T_s p)\equiv_\T\varphi(p)\equiv_\T\varphi(S_i p)$ for every
$p,s,i$. There exist a Borel set $K$ with $\nu(K)>7/8$, a finite-valued
Borel map $q$ with values in $\N$, and a single partial oracle algorithm
$\Gamma$ such that
\[
 p,T_w p\in K
 \quad\Longrightarrow\quad
 \Gamma^{\varphi(p)}(q(p),w)=\varphi(T_w p).
\]
Here equality means that every bit is computed correctly. No condition
is imposed on the intermediate points of the word.
\end{lemma}

\begin{proof}
At each $p$ take the least indices of Turing reductions
\begin{equation}\label{eq:localindices}
 \varphi(p)\longmapsto\varphi(S_i T_s p),
 \qquad
 \varphi(S_i p)\longmapsto\varphi(p)
\end{equation}
for all $s,i$. This finite tuple of integers is Borel in $p$,
since correctness of any index is Borel. Put $\delta=1/128$.
We may approximate the tuple by a function of the cell $q(p)$ of one
finite partition, with a Borel error set $U$ of measure at most
$\delta$. Indeed, retain finitely many values covering all but
$\delta/2$ of the space, approximate their preimages by unions of cells
with total symmetric difference below $\delta/2$, then resolve overlaps
in a fixed order. Such approximation follows from generation by the
increasing finite algebras. The transitions on cell numbers for all
$T_s,S_i$ are exact. All the index and transition tables are finite
and can be built into an algorithm.

Define algorithms $A_w$ recursively, with input $q(p)$ and oracle
$\varphi(p)$. For the empty word copy the oracle. For $sw$ let
$u=T_{sw}p$. For each $i<k$, use the forward reduction predicted by the table
in~\eqref{eq:localindices} at $p$, run $A_w$ on the result with
the cell number of $S_iT_s p$, and apply the predicted reverse reduction at
$u$ to the output. All required cell numbers are computable from
$q(p)$ and the word and branch indices. The intended intermediate reals
are $\varphi(S_iT_s p)$ and $\varphi(S_i u)$, since $T_w$ commutes
with $S_i$. For each requested bit simulate the $k$ branches in
parallel and return the first bit supported by a strict majority.
Queries to an intermediate oracle are answered by simulating the
preceding algorithm. A branch with an unanswered query may wait forever.
If $p,u\notin U$ and a strict majority of the recursive computations
are correct on all bits, the result is correct on all bits.

Write $M_{1/2}$ for the operator in~\eqref{eq:shrink} with threshold
$k/2$. Define Borel sets
\[
 B_{\varnothing}=\varnothing,\qquad
 B_{sw}=U\cup T_{sw}^{-1}U\cup T_s^{-1}M_{1/2}(B_w).
\]
Induction shows that $A_w$ is correct outside $B_w$, and
$\nu(B_w)\leq4\delta$. Indeed $4\delta\leq 1/16$ and the inductive
bound is $2\delta+\nu(B_w)/2$. This bound is uniform in the length
of the word, but we need simultaneous correctness.

To make the exceptional probabilities summable over words, we pad
each word on the left with copies of the identity. This leaves its
endpoints unchanged and creates additional rounds of voting. First
we discard a single exceptional set at the endpoints.
Set $V_0=U$, $V_{n+1}=U\cup M(V_n)$ and $V=\bigcup_n V_n$.
These sets increase, each has measure at most $2\delta$ by
\eqref{eq:shrink}, and $M(V)\subseteq V$ because the list is finite.
For each $w$ put
\[
 D_{w,n}=B_{0^n w}\setminus (V\cup T_w^{-1}V).
\]
We claim that $D_{w,n+1}\subseteq M(D_{w,n})$. For $p\in D_{w,n+1}$,
at least half the $S_i p$ belong to $B_{0^n w}$, since the leading
letter is the identity and both endpoints lie outside $V$. Fewer than
an eighth lie in $V$, and fewer than an eighth have $T_w S_i p\in V$,
by commutation and $M(V)\subseteq V$. At least an eighth therefore
belong to $D_{w,n}$. It follows that $\nu(D_{w,n})\leq 4\delta\,2^{-n}$.

Enumerate the words computably without repetition as $(w_j)_{j\geq 0}$.
Take
\[
 K=X\setminus\left(V\cup\bigcup_{j\geq 0}D_{w_j,j+1}\right).
\]
Then $\nu(K)\geq 1-6\delta>7/8$. For $w=w_j$ run $A_{0^{j+1}w}$.
When both endpoints belong to $K$ the starting point is outside
$B_{0^{j+1}w}$, as required.
\end{proof}

\subsection{A finite family with a spectral gap}

We construct the maps $S_i$ in two steps. First we obtain an averaging
operator on a pair of auxiliary reals. Then we use those reals to
randomize a matrix by right multiplication, leaving left multiplication
available for the maps $T_s$. An average over transformations always
means the equally weighted average of the pullbacks $f\mapsto f\circ S$.

\begin{lemma}\label{lem:auxgap}
On $\C^2$ with fair product measure there is a finite list of computable
measure-preserving bijections with computable inverses, each inducing
a permutation on the pairs of prefixes of every common length, whose
average $A$ satisfies
\[
 \|Af\|_2^2\leq \frac{1}{8192}\|f\|_2^2
 \qquad\text{if }\int f=0 .
\]
\end{lemma}

\begin{proof}
Write $z=(z_0,z_1)$ and use addition modulo two on bits. Let $P$ average
over all $2^{32}$ choices of flips among the first $16$ bits of each real. For $p=0,1$ and
$1\leq r\leq 16$ let $L_{p,r}$ fix $z_{1-p}$ and replace
\[
 z_p(i)\ \longmapsto\ z_p(i)+z_{1-p}(i-r),
\]
where $z_{1-p}(j)=0$ for $j<0$. These shears
are involutions and permute pairs of prefixes. Let $A_p$ average
over the $16$ shears of orientation $p$.

It suffices initially to consider a mean-zero function $f$ of finitely
many bits. Expand $g=Pf$ in the orthonormal Walsh characters
\[
 \chi_E(z)=\prod_{(i,p)\in E}(-1)^{z_p(i)}
 \qquad(E\subseteq_{\mathrm{fin}}\N\times\{0,1\}).
\]
The constant term vanishes, and averaging the flips kills every
character involving a position with $i<16$. Write $g=g_0+g_1$ according to whether the
lexicographically first position $(i,p)$ has $p=0$ or $p=1$.
The two summands are orthogonal. In a character of $g_p$ with first
position $(i,p)$, substitution of $L_{p,r}$ leaves the first index
on side $p$ equal to $i$ and makes the first index on the other side
exactly $i-r$. Indeed there was no earlier bit to cancel that term.
The transformed character thus determines $r$. For distinct $r$
the functions $g_p\circ L_{p,r}$ are orthogonal, and hence
$\|A_p g_p\|_2^2=\|g_p\|_2^2/16$.

Using $\|u+v\|^2\leq 3\|u\|^2+\tfrac32\|v\|^2$ and contractivity on
the other summand gives
\[
 \|A_p g\|_2^2\leq \tfrac14\|g_p\|_2^2+\tfrac32\|g_{1-p}\|_2^2.
\]
By convexity the operator $A_*=\tfrac12(A_0+A_1)P$ therefore satisfies
$\|A_* f\|_2^2\leq \tfrac78\|f\|_2^2$. The estimate extends by density
to all mean-zero $L^2$ functions. Take $A=A_*^{72}$, since
$(7/8)^{72}<1/8192$. Each composition of finite averages is again
a finite average over the list of all compositions, with multiplicity.
\end{proof}

Let $G$ be the group of infinite upper unitriangular matrices over
$\mathbb F_2$, with rows and columns indexed from $0$. A product entry
uses only a finite interval of indices. Give the strictly upper
triangular entries independent fair bits. This is Haar probability
measure, since each finite leading square is uniform on its finite
unitriangular group. Code such a matrix by a real, listing entries in
order of increasing column and then increasing row. Both multiplication
and inversion are computable in these codes. On
\[
 X=G\times\C^2,\qquad (g,z)=(g,z_0,z_1),
\]
use product probability $\nu$. At level $n$ our finite partition
records the leading $n\times n$ square and the first $\binom n2$ bits of
each auxiliary real. These partitions increase and generate the Borel
sets.

\begin{lemma}\label{lem:matrixgap}
There is a list $(S_i)_{i<k}$ on $X$ satisfying~\eqref{eq:shrink}.
Its members are computable measure-preserving bijections with computable
inverses, permute the cells at every level and commute with every left
multiplication on $G$.
\end{lemma}

\begin{proof}
Let $h(z_0)$ denote the matrix coded by $z_0$, and put
$J(g,z)=(g h(z_0),z)$. Right multiplication preserves the uniform
law at every level. Thus $J$ has all the stated structural properties,
as do the transformations in Lemma~\ref{lem:auxgap} acting only on $z$.
Let $\widetilde A$ be their average on $X$. Use the list giving the
operator $R=\widetilde A J^*\widetilde A$, where $J^*f=f\circ J$.

For mean-zero $f\in L^2(X)$ decompose $f=f_0+f_1$ orthogonally, where
$f_0(g)$ is the average over $z$. Then $f_1$ has mean zero on almost
every $z$-fiber. So does $J^* f_0$, because for each fixed $g$ the
matrix $g h(z_0)$ is uniform. As $\widetilde A f_0=f_0$, we can apply
Lemma~\ref{lem:auxgap} to the outer average for $f_0$ and the inner
average for $f_1$. The remaining operators are contractions, so
\[
 \|Rf\|_2^2\leq 2\|Rf_0\|_2^2+2\|Rf_1\|_2^2
 \leq \frac{2}{8192}\|f\|_2^2\leq \frac{1}{1024}\|f\|_2^2 .
\]
If $t=\nu(B)\leq 1/16$, then on $M(B)$ we have
$R\mathbf 1_B-t\geq 1/16$. Applying the bound to $\mathbf 1_B-t$
gives $\nu(M(B))\leq 256t/1024\leq t/2$.
\end{proof}

\subsection{Testing the bits of the base}

Identify $X$ with $\C^2$ by taking $x(j)=g_{0,j+1}$ and coding the
remaining free entries and the two auxiliary reals in $y$ by a fixed
computable rearrangement. This preserves fair product measure and
Turing degree in both directions. Write
\[
 d_r(y)=(g_{r,j+1})_{j\geq0}\qquad(r\geq 1).
\]
The first $1$ in $d_r(y)$ is at position $r-1$, the diagonal
entry of row $r$. For a finite
$E\subseteq\{i+2,i+3,\ldots\}$ let
\[
 D_{i,E}(x,y)=\left(x+\sum_{r\in E}d_r(y),y\right)
\]
with coordinatewise addition modulo two. For fixed $y$ the translations
so obtained are dense among all translations fixing the first $i+1$
bits. Indeed, to prescribe any further finite string, successively use
the row with leading $1$ at each required position.

\begin{lemma}\label{lem:matrixwords}
For each $b$ there is a finite list $(T_s)_{s<d}$ of left
multiplications on $G$ fixing the auxiliary reals, with $T_0$ the
identity. The maps and their inverses are computable relative to $b$.
There is a computable assignment of words $w(i,c,E)$, independent of
$b$, for $c\in\{0,1\}$ and $E$ as above, such that
\[
 T_{w(i,c,E)}=
 \begin{cases}
  \mathrm{id} &\text{if } c=b(i),\\
  D_{i,E} &\text{if } c\ne b(i).
 \end{cases}
\]
\end{lemma}

\begin{proof}
Let $U_r$ add row $r$ to row zero for $r\geq1$. Take as letters
the identity, $U_1$, and the six operations $V_{p,a}$, for
$p\in\{0,1\}$ and $a\in\{*,0,1\}$. The latter add row $r+1$ to
row $r$ simultaneously for all $r\geq1$ of parity $p$ such that
$a=*$ or $a\ne b(r-1)$. The source rows are unchanged, so each
operation is an involution. These are left multiplications by
unitriangular matrices computable from $b$.

For $V=V_{p,a}$ the word $U_r V U_r V$ adds to row zero the sum of
row $r$ before and after $V$, restoring all other rows. It therefore
acts as $U_{r+1}$ if row $r$ is changed by $V$ and as the identity
otherwise. Using $a=*$ and the parity of $r$ gives words for all
$U_r$ by recursion. Starting with $U_{i+1}$, take the same fourfold
product with $a=c$ and the parity of $i+1$. This gives $U_{i+2}$
for a wrong guess and the identity for a correct guess. Iterating
with $a=*$ gives the same conditional operation for every later row,
since the fourfold product with the identity in place of $U_r$ is
itself the identity. Concatenate these words for $r\in E$.
\end{proof}

\subsection{From the bit tests to an atom}

\begin{proof}[Proof of Proposition~\ref{prop:localatom}]
Use the two lists from Lemmas~\ref{lem:matrixgap} and
\ref{lem:matrixwords}. Left multiplication permutes the cells of each
finite partition and preserves measure. All maps in either list
preserve the degree of $b\join x\join y$, since they and their
inverses are computable from $b$. The hypotheses of
Lemma~\ref{lem:translation} thus hold. Take $K,q,\Gamma$ as there.

For every $p=(x,y)\in K$ there is an $i$ such that
\begin{equation}\label{eq:pinlocal}
 \forall E\subseteq_{\mathrm{fin}}\{i+2,i+3,\ldots\}\quad
 D_{i,E}p\in K\ \Longrightarrow\
 \varphi(D_{i,E}p)=\varphi(p).
\end{equation}
Indeed, suppose this fails for every $i$. With the single integer
$q(p)$ built into a program and oracle $\varphi(p)$, on input $i$
dovetail the computations
$\Gamma^{\varphi(p)}(q(p),w(i,c,E))$ for both guesses and all finite
$E$, comparing each output bit with the oracle. The correct guess
always returns to $p$ and can never produce a discrepancy. For the
wrong guess some $E$ returns to $K$ with a different output, so a
discrepancy is eventually found. Return the opposite of the discrepant
guess. This computes $b$ from $\varphi(p)$, a contradiction. In
particular the search has no need to recognize membership in $K$.

Apply the argument also to $(y,x)\mapsto\varphi(x,y)$, using $y$
as the first row. On pulling the resulting set back under the swap,
its intersection with $K$ has positive measure. Condition
\eqref{eq:pinlocal} is Borel for each $i$ by countability of the
finite sets $E$. Passing to a Borel subset $R$ of positive measure,
we may fix the indices $i,j$ witnessing this condition in the two
directions and also the prefixes of $x,y$ of lengths $i+1,j+1$.

Fix $y$. On the section $R_y=\{x:(x,y)\in R\}$ the function
$x\mapsto\varphi(x,y)$ is essentially constant. Otherwise some
output bit splits the section into two positive-measure sets.
Choose cylinders of the same length, extending the fixed prefix,
in which the respective sets have relative measure greater than
$1/2$. This is possible by the density theorem. By the leading
ones of the rows, some $D_{i,E}$ translates the first cylinder
onto the second at this $y$. Thus it takes a point of the first set
into the second, contradicting~\eqref{eq:pinlocal}. The same argument
applies to each section $R^x=\{y:(x,y)\in R\}$.

For clarity, the two section constants can be chosen as Borel functions
$a(y),c(x)$ by setting a bit to $1$ precisely when it is $1$ on a
positive-measure subset of the corresponding section. By Fubini,
$\varphi(x,y)=a(y)=c(x)$ almost everywhere on $R$. Choose $y_0$
such that a positive-measure set of $x$ in $R_{y_0}$ has
$c(x)=a(y_0)$ and $\mu(R^x)>0$. Such a choice exists since the
points of $R$ on null sections $R^x$ form a null set. Integrating
over those $x$ now gives positive product measure to the fiber
$\varphi^{-1}(\{a(y_0)\})$.
\end{proof}
\section{Random least points of closed sections}\label{sec:marks}

\subsection{Relative randomness}
Let $\MLR^x$ be the class of Martin-L\"of random reals relative to
$x$. We recall the facts we need, using the fair-coin measure throughout.
A test relative to $x$ is a uniformly $x$-c.e.\ sequence of open sets
of measures at most $2^{-n}$ at level $n$. A real is in $\MLR^x$ if
it avoids the intersection of every such test. We fix a universal test
$(\mathcal U_n^x)_n$, uniformly effectively open in $(x,z)$, so that
\[
 z\in\MLR^x \quad\Longleftrightarrow\quad
    (\exists n)\ z\notin\mathcal U_n^x.
\]
We use van Lambalgen's theorem in its relativized, symmetric form
\begin{equation}\label{eq:vl}
 r\in\MLR^x\ \text{ and }\ z\in\MLR^{x\join r}
 \quad\Longleftrightarrow\quad
 z\in\MLR^x\ \text{ and }\ r\in\MLR^{x\join z}.
\end{equation}
For these standard facts see Downey and Hirschfeldt~\cite{DH}.
In particular, if $z\in\MLR^x$, then $z\in\MLR^{x\join r}$ for almost
all $r$. Also, a $\Pi^0_1(x)$ class containing an $x$-random real
has positive measure. Otherwise its decreasing clopen approximations
would effectively supply a test by waiting for their measures to
drop below successive bounds.

\begin{lemma}\label{lem:avoid}
For every conull Borel set $A\subseteq\C$ we have $\MLR^x\subseteq A$
for all sufficiently high $x$.
\end{lemma}
\begin{proof}
Choose open covers of $\C\setminus A$ of measures at most $2^{-n}$.
Their sequence is a test relative to any oracle computing a code
for the sequence.
\end{proof}

Here and below an arbitrary closed subset of a finite product of
Cantor spaces can be made effectively closed by including a code for
its open complement in the base. Its sections at parameters computable
in $x$ are then $\Pi^0_1(x)$, uniformly in those parameters. We use
effective compactness in the following elementary form. If a closed
subset of $\C$ is given by an enumeration of its complement, containment
in a given effectively open set is semidecidable. Search for a finite
cover of $\C$ by cylinders from the two open sets.

\begin{lemma}[Basis for randomness, {\cite[Theorem~4.2]{RS}}]\label{lem:basis}
If $P$ is a nonempty $\Pi^0_1(x)$ class and $z\in\MLR^x$, some
$c\in P$ satisfies $z\in\MLR^{x\join c}$.
\end{lemma}
\begin{proof}
The classes $\{y:(\forall c\in P)\ y\in\mathcal U_n^{x\join c}\}$
are uniformly effectively open relative to $x$ by effective compactness
in $c$. Each has measure at most $2^{-n}$, by fixing any $c\in P$.
Since $z$ misses one level, some $c$ witnesses the conclusion.
\end{proof}

We will also use a version in which the compact set of possible
witnesses varies with the random real.
\begin{lemma}\label{lem:relation}
Let $J\subseteq\C^3$ be closed. Suppose that for every $n$ there is
a $k$ such that for every $r$ and every open $U$ of measure at most
$2^{-k}$,
\[
  \mu\{m:(\forall z)\ (J(r,m,z)\Longrightarrow z\in U)\}\le 2^{-n}.
\]
Then for all sufficiently high $w$, for every $r\leq_T w$ and
$m\in\MLR^w$, some $z\in\MLR^w$ satisfies $J(r,m,z)$.
\end{lemma}
\begin{proof}
Include a code for $J$ and a sequence $k(n)$ of witnesses in the base.
For fixed $w$ above this base and $r\leq_T w$, substitute
$U=\mathcal U_{k(n)}^w$ in the display. The sets of $m$ so obtained
are uniformly effectively open relative to $w$ by compactness in $z$.
They form a test. Missing one level gives the required $z$.
\end{proof}

\subsection{Least arrays}
Use a computable pairing to write $z\in\C$ as an array of rows
$(z_i)_{i\in\N}$. Fix a well-order $\prec$ of $\N$. For distinct
arrays $z,z'$ let $z<_{\prec}z'$ if, at the $\prec$-least row at
which they differ, $z$ has the lexicographically smaller row, with
$0$ preceding $1$. Write $\min_\prec P$ for the least element of
a nonempty closed $P\subseteq\C$. It exists by successively fixing the
least possible bit in the induced well-order of the coordinates.
At limit stages the remaining closed sets have nonempty intersection
by compactness.

For a closed $K\subseteq\C^2$ let $K_x=\{z:(x,z)\in K\}$. The
partial map $x\mapsto\min_\prec K_x$ has closed domain and is Borel
there. Indeed, the condition that some member of $K_x$ precedes
$z$ with a specified first differing bit is closed in $(x,z)$, by
compact projection. Taking a countable union gives a Borel test
for the existence of an earlier member. One can also read the least
point by Borel recursion on the coordinates. At each step the test
for an extension with the chosen earlier coordinates and a zero
at the current position is closed in $x$ and the earlier coordinates,
again by compact projection. These arguments work unchanged with
a finite tuple of parameters.

\begin{definition}
For the fixed order $\prec$ let
\[
 \Marks_\prec(x)=
 \{z\in\MLR^x:z=\min_\prec P
     \text{ for some nonempty }\Pi^0_1(x)\text{ class }P\}.
\]
An element of this set is a \emph{mark} at $x$.
\end{definition}

There is a sequence $(K^e)_{e\in\N}$ of effectively closed subsets of
$\C^2$ whose sections $K^e_x$ list the $\Pi^0_1(x)$ classes. Take
complements of the universal list of oracle enumerations of open sets.
Thus the marks at $x$ are enumerated by countably many partial Borel
maps with Borel domains, by requiring that the least point be
$x$-random. They exist at every $x$, since $\C\setminus\mathcal U_1^x$
is a nonempty effectively closed class relative to $x$ consisting of
$x$-random reals. We will use the implication
\begin{equation}\label{eq:liftmark}
 z\in\Marks_\prec(x),\quad x\leq_T w,\quad z\in\MLR^w
     \quad\Longrightarrow\quad z\in\Marks_\prec(w)
\end{equation}
with the same closed class as witness.

\begin{lemma}[Continuous selection]\label{lem:selection}
Let $U\subseteq\C^2$ be Borel. Suppose cofinally many $w$ admit a
$z\in\Marks_\prec(w)$ with $(w,z)\in U$. There are a continuous
$g\colon\C\to\C$ and a closed $K\subseteq\C^2$ such that for every $x$,
\[
  x\leq_T g(x),\qquad K_x\ne\varnothing,\qquad
  z_x=\min_\prec K_x\in\MLR^{g(x)},\qquad (g(x),z_x)\in U .
\]
Moreover $g(x)\equiv_T x$ on a cone.
\end{lemma}
\begin{proof}
For one fixed $e$ the set $P$ of $w$ for which $K^e_w$ supplies
such a mark is cofinal, by countability. This set is Borel. Let I
write $x$ and II write $w$ in alternating bits, with II winning if
$w\in P$ and $x\leq_T w$. A strategy for I can be defeated by playing
a $w\in P$ computing that strategy, since then the resulting $x$ is
computable from $w$. Borel determinacy gives a winning strategy for II.
It defines a continuous $g$ with $w=g(x)$. Set
$K=\{(x,z):(g(x),z)\in K^e\}$. The last assertion follows on the cone
above a code for the strategy.
\end{proof}

\begin{lemma}[Fixing a least point]\label{lem:freeze}
Let $J\subseteq\C^3$ be closed. For every sufficiently high $x$ the
following implication holds. Suppose that for every $r$ the section
$J_{x,r}$ is nonempty and its least point is in $\MLR^{x\join r}$.
Then there is a $z\in\Marks_\prec(x)$ such that
\[
       \mu\{r:z=\min_\prec J_{x,r}\}>0 .
\]
\end{lemma}
\begin{proof}
Take $x$ computing a code for $J$. Restrict $r$ to the nonempty
$\Pi^0_1(x)$ class $D=\C\setminus\mathcal U_1^x$ and form
\[
 P=\{y:(\exists r\in D)\ J(x,r,y)\}.
\]
Effective compactness makes $P$ a nonempty $\Pi^0_1(x)$ class. Let
$z=\min_\prec P$ and choose any $r\in D$ witnessing $z\in P$. The
point $z$ must be least in $J_{x,r}$, since the entire section lies
in $P$. Thus $r\in\MLR^x$ and $z\in\MLR^{x\join r}$. By~\eqref{eq:vl},
$z\in\MLR^x$ and $r\in\MLR^{x\join z}$. In particular $z$ is a mark
at $x$. The $\Pi^0_1(x\join z)$ class
\[
        \{s\in D:J(x,s,z)\}
\]
contains $r$ and therefore has positive measure. For every $s$ in this
class the same minimality argument gives $z=\min_\prec J_{x,s}$.
\end{proof}

\section{Excluding Borel readings of marks}\label{sec:exclusion}

\begin{theorem}[Exclusion]\label{thm:exclusion}
Suppose that $\F$ is steady and is not constant on any cone.
Fix a well-order $\prec$ of the rows and a sequence of Borel maps
$f_n\colon\C\to\C$. On a cone of $x$ we have
\[
  \deg_T(f_n(m))\ne\F(x)
  \qquad\text{for every }m\in\Marks_{\prec}(x)\text{ and every }n\in\N.
\]
\end{theorem}

It suffices to consider a single map, since we can intersect countably
many cones. Call a Borel map $f$ \emph{excluded} if the conclusion holds
for $f$. The idea is to vary a mark by an order-preserving change of
variables. In one direction the change must preserve enough randomness
to apply Lemma~\ref{lem:freeze}. In the other direction it must vary
the value of $f$ enough to avoid a prescribed degree. The main difficulty
is that $f$ may extract information from a sequence of rows cofinal in
a limit ordinal.

\subsection{Changing the least point}

Write $u(a)=\sum_{k\ge 0}a(k)2^{-k-1}$ for the binary value of a row or
real $a$. Let $A$ be the conull Borel set of arrays $m$ such that
$u(m_i)$ is nondyadic for every row $i$. A strict lexicographic
comparison with such a row gives a strict comparison of binary values.

\begin{lemma}\label{lem:change-mark}
Under the assumptions on $\F$ in Theorem~\ref{thm:exclusion}, let
$g\colon\C\to\C$ be Borel. Suppose that $T_r(z)$ is jointly Borel in
$(r,z)\in\C^2$ and $J\subseteq\C^3$ is closed, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $J(r,T_r(z),z)$ holds for all $r,z$.
If $J(r,m,z)$ and $m,z\in A$, then $m=T_r(z)$ and
\[
   J(r,m',z')\ \text{ and }\ z'<_{\prec}z
     \quad\Longrightarrow\quad m'<_{\prec}m.
\]
\item For every $r$ and Borel $E\subseteq\C$,
\begin{equation}\label{eq:ex-cost}
   \mu(E)^2\le 2\mu(T_r^{-1}(E)).
\end{equation}
\item For almost all $z$, the law of $g(T_r(z))$ for fair $r$ is atomless.
\end{enumerate}
Then $g$ is excluded.
\end{lemma}

\begin{proof}
Suppose the contrary. By Lemma~\ref{lem:selection} applied to
$\deg_T(g(m))=\F(w)$, there is a closed $K\subseteq\C^2$ such that on
a cone of $w$ its section $K_w$ has a $<_{\prec}$-least point $m(w)$ with
\[
    m(w)\in\MLR^w,\qquad \deg_T(g(m(w)))=\F(w).
\]
Here we have used degree invariance to replace the input selected by the
lemma by the Turing-equivalent $w$ in the output degree.

For open $U$ the set $E=\{m:\forall z\,(J(r,m,z)\Rightarrow z\in U)\}$
is open by compactness. By (i), $T_r^{-1}(E)\subseteq U$, so that
$\mu(E)\le\sqrt{2\mu(U)}$ uniformly in $r$. Thus Lemma~\ref{lem:relation}
applies to $J$. Consider the closed family
\[
   L=\{(x,r,z):\exists m\,((x\join r,m)\in K\ \land\ J(r,m,z))\}.
\]
It is closed because the quantified variable ranges over a compact space.
For $x$ on a sufficiently high cone and \emph{every} $r$, put $w=x\join r$.
Since $r\le_T w$, Lemma~\ref{lem:relation} supplies $z\in\MLR^w$ with
$J(r,m(w),z)$. We may assume $m(w),z\in A$ by Lemma~\ref{lem:avoid}.
Any earlier point of $L_{x,r}$ would, by (i), yield an earlier point of
$K_w$. Hence $z$ is the least point of $L_{x,r}$ and $m(w)=T_r(z)$.

By Lemma~\ref{lem:freeze}, for $x$ sufficiently high there is a single
$z\in\Marks_{\prec}(x)$ which is this least point for a positive-measure
set of parameters $r$. We can require that (iii) holds at every such $z$ by
Lemma~\ref{lem:avoid}. Indeed the exceptional set is Borel, as atomlessness
is equivalent to zero probability of equality for two independent samples.
By steadiness, on a positive-measure subset of these $r$ we have
\[
     \deg_T(g(T_r(z)))=\F(x\join r)=\F(x).
\]
This contradicts (iii), since each degree is countable.
\end{proof}

\subsection{Removing the conditional atoms}\label{sec:ex-atoms}

For an initial segment $D$ of the row order, let $\mathcal G_D$ be the
$\sigma$-algebra generated by the rows in $D$. Say that a function
\emph{depends on $D$} if it takes equal values on arrays agreeing on those
rows. Write $\nu^f_{D,m}$ for the law of $f$ when the rows in $D$ are
fixed as in $m$ and all other rows are independently resampled.
This gives a Borel probability kernel, defined at every $m$, by
integration over a fixed product space. We use the same convention for
conditional expectations given $\mathcal G_D$. Put $D_i=\{j:j\prec i\}$.

We prove by induction on $D$ that every Borel map depending on $D$ is
excluded. For $D=\varnothing$ the map has constant value $y$. The Borel
invariant set $\{x:\F(x)=\deg_T(y)\}$ contains no cone, so its complement
contains one. Suppose now that $D$ is nonempty and the assertion holds
for all $D_i$ with $i\in D$. Fix a Borel $f$ depending on $D$ and put
\[
   R=\{m:\nu^f_{D_i,m}(\{f(m)\})=0\ \text{for all } i\in D\}.
\]
This set is Borel by the kernel formula and depends on $D$.

On a cone, any mark $m$ at $x$ with $\deg_T(f(m))=\F(x)$ must belong
to $R$. Indeed, all atoms of $\nu^f_{D_i,m}$ occur among countably many
Borel functions of the rows in $D_i$. To see this, use the quantiles at
rational levels $t\in(0,1)$ in the ordinary binary lexicographic order
on $\C$. At each split of a cylinder, go left if the cumulative mass
through its left child is at least $t$, and right otherwise. The decisions
are Borel in the kernel. An atom $a$ is selected for every $t$ strictly
between the masses of $\{y:y<_{\rm lex}a\}$ and $\{y:y\le_{\rm lex}a\}$.
Apply the induction hypothesis to all these functions for all $i\in D$
and intersect the resulting cones.

Define $g(m)=f(m)$ on $R$, and off $R$ let $g(m)$ be the array obtained
by setting the rows outside $D$ to zero. Then $g$ is Borel, depends on $D$,
and satisfies
\begin{equation}\label{eq:ex-diffuse}
   \nu^g_{D_i,m}\text{ is atomless for every } i\in D
   \text{ and every }m.
\end{equation}
In fact, with the rows in $D_i$ fixed, if a value $y$ occurs on $R$
then the conditional $f$-mass at $y$ is zero by the definition of $R$.
Off $R$, specifying $g(m)=y$ fixes the entire free row $i$, also a null
event. Excluding $g$ therefore suffices to exclude $f$.

\subsection{An initial segment with a last row}

If $D$ has last row $i$, change only this row. For $s,t\in[0,1]$ put
\[
   b_s(t)=t+(s-\tfrac12)t(1-t).
\]
Define $J(r,m,z)$ by $m_j=z_j$ for $j\ne i$ and
$u(m_i)=b_{u(r)}(u(z_i))$. Let $T_r(z)$ use a fixed Borel choice of
binary expansion for the new value. The relation is closed. Each $b_s$
fixes the endpoints and has derivative between $1/2$ and $3/2$. Strict
increase and uniqueness at nondyadic values give (i) of
Lemma~\ref{lem:change-mark}, including the comparison with an arbitrary
second triple. The law of $T_r(z)$ for fair $z$ has density at least
$2/3$ with respect to $\mu$, giving \eqref{eq:ex-cost}. For fixed $z\in A$,
the value of the new row is a nonconstant affine function of the uniform
variable $u(r)$. Its law on binary sequences is absolutely continuous
with respect to fair measure. Since $g$ depends only on the rows through
$i$, condition \eqref{eq:ex-diffuse} now gives (iii).

\subsection{A limit of rows}

Suppose $D$ has no last row. We construct transformations satisfying
Lemma~\ref{lem:change-mark} by applying small biases in successive blocks
of rows. We use the two different summability properties of
$\delta_n=1/(n+4)$. The sum of the squares controls the change of measure.
The divergence of the sum itself forces two independent choices of the
biases to give different values of $g$ almost surely.

\smallskip
\noindent\emph{Choosing tests.}
Choose strictly increasing initial segments $I_n=D_{i_n}$ with $i_n\in D$,
$I_0=\varnothing$ and $\bigcup_n I_n=D$. We choose them recursively along
with clopen sets $U_n,B_n\subseteq\C$ such that $B_n$ depends on $I_{n+1}$
and, writing $p_n=\mathbb E_\mu[\mathbf 1_{B_n}\mid\mathcal G_{I_n}]$,
\begin{equation}\label{eq:ex-tests}
   \mu(B_n\mathbin{\triangle}g^{-1}(U_n))\le 2^{-n},
   \qquad \int(p_n-\tfrac12)^2\,d\mu\le 2^{-n}.
\end{equation}
Given $I_n$, color the length-$k$ cylinders of the output space
independently with two equally likely colors, and let $U$ be the union
of those of the first color. For $\nu=\nu^g_{I_n,m}$,
\[
  \mathbb E_{\rm color}\big[(\nu(U)-\tfrac12)^2\big]
      =\tfrac14\sum_{|\sigma|=k}\nu([\sigma])^2
      \longrightarrow 0.
\]
The sum is the probability that two independent samples agree up to
length $k$, which tends to zero by \eqref{eq:ex-diffuse}. Integrating
in $m$ and using bounded convergence gives $U_n$ with integrated squared
deviation less than $2^{-n-1}$. Approximate $g^{-1}(U_n)$ in measure to
within $2^{-n-1}$ by a clopen $B_n$ using only finitely many bits in $D$.
This is possible by clopen approximation in the product on $D$.
Conditional expectation contracts the $L^1$ norm and
$t\mapsto(t-\tfrac12)^2$ is $1$-Lipschitz on $[0,1]$, giving
\eqref{eq:ex-tests}. Take $i_{n+1}$ above $i_n$ and all rows used by $B_n$,
and above the $n$th member of a fixed enumeration of $D$.

\smallskip
\noindent\emph{Changing the conditional distribution.}
For $r\in\C$ set $\epsilon_n(r)=2r(n)-1$ and
\begin{equation}\label{eq:ex-bias}
    d_{n,r}(m)=1+\epsilon_n(r)\delta_n
                         \big(\mathbf 1_{B_n}(m)-p_n(m)\big).
\end{equation}
This positive function depends on finitely many bits in $I_{n+1}$ and has
conditional mean one given $\mathcal G_{I_n}$. We construct $m=T_r(z)$
in order of blocks. Given the already chosen rows of $m$ in $I_n$, the
fresh fair rows of $z$ in $I_{n+1}\setminus I_n$ are to produce rows
with density $d_{n,r}$ relative to fair product measure on that block.
Rows outside $D$ will be copied unchanged.

Here are the details that ensure the required closed relation and order
property. List the finitely many rows of the new block used by $d_{n,r}$
as $j_1\prec\cdots\prec j_\ell$. Use the same list for either sign.
Copy all other rows of the block. For $0\le k\le\ell$, let $d^{(k)}$
be the result of integrating $d_{n,r}$ over the listed rows after $j_k$,
with $d^{(0)}=1$ and $d^{(\ell)}=d_{n,r}$. Thus at step $k\ge 1$ the
conditional density on row $j_k$ is
\[
   h_k(a)=\frac{d^{(k)}(m_{I_n},m_{j_1},\ldots,m_{j_{k-1}},a)}
                 {d^{(k-1)}(m_{I_n},m_{j_1},\ldots,m_{j_{k-1}})}.
\]
Here $m_{I_n}$ denotes the already produced rows. Each $h_k$ is positive
and integrates to one. Require
\begin{equation}\label{eq:ex-transport}
   \int_{a<_{\rm lex}m_{j_k}} h_k(a)\,d\mu(a)=u(z_{j_k}).
\end{equation}
As a function of $u(m_{j_k})$ the left side is a strictly increasing
continuous bijection of $[0,1]$ onto itself. Indeed the integral is the
distribution function of the binary value under a positive bounded
density, and dyadic ambiguities have measure zero. Invert this function
and use a fixed Borel binary expansion. This defines $T_r(z)$ jointly
Borel, since the dependence of each density on preceding rows is through
finitely many bits. The inverse distribution construction gives the
required conditional law, as the successive density ratios telescope.

Let $J(r,m,z)$ be defined by all the copying requirements and
\eqref{eq:ex-transport}, allowing either expansion at a dyadic value.
Each equation is closed, since its parameters use only a sign and
finitely many earlier bits, and the binary value is continuous.
Consequently $J$ is closed. If $J(r,m,z)$ and $m,z\in A$, compare it
with $J(r,m',z')$. As long as the rows of $z'$ and $z$ agree, induction
in $\prec$ gives equality of the corresponding output rows, using
uniqueness of the expansions in $m$. At the first row where $z'$ is
lexicographically smaller, the binary value is strictly smaller since
$z\in A$. The two distributions used at this row coincide, so the output
row is strictly smaller as well. Taking $z'=z$ also proves $m=T_r(z)$.
This verifies (i).

\smallskip
\noindent\emph{Controlling the change of measure.}
For fixed $r$ put $q_{N,r}=\prod_{n<N}d_{n,r}$. The law of $T_r(z)$ on
the rows of $I_N$ has density $q_{N,r}$ by the conditional construction.
This remains true on adjoining the unchanged independent rows outside $D$.
For $|t|\le 1/4$ we have $(1+t)^{-1}\le 1-t+2t^2$, and hence
\[
 \mathbb E_\mu[d_{n,r}^{-1}\mid\mathcal G_{I_n}]\le 1+2\delta_n^2,
 \qquad
 \int q_{N,r}^{-1}\,d\mu
   \le \exp\Big(2\sum_{n\ge 0}\delta_n^2\Big)
   \le e^{2/3}<2.
\]
The second bound follows by successive conditioning and
$\sum_{k\ge 4}k^{-2}\le\int_3^\infty t^{-2}\,dt$.
Every clopen $E$ depends only on rows of $I_N$ and rows outside $D$ for
some $N$. Cauchy--Schwarz gives
\[
    \mu(E)^2
      \le \int_E q_{N,r}\,d\mu\int_E q_{N,r}^{-1}\,d\mu
      \le 2\mu(T_r^{-1}(E)).
\]
The monotone class theorem gives \eqref{eq:ex-cost} for all Borel $E$.
We also have the exact identity
\begin{equation}\label{eq:ex-average}
    T_r(z)\ \text{has law }\mu\text{ for independent fair }r,z.
\end{equation}
Indeed, for each fixed $m$ the average of $q_{N,r}(m)$ over $r$ is one
by independence of the signs. This proves the identity on clopen sets.

\smallskip
\noindent\emph{Separating two readings.}
Take independent fair $r,s,z$ and write $M=T_r(z)$ and $M'=T_s(z)$.
The two arrays use the \emph{same} $z$. Fix $b\in\N$ and for $n\ge b$ let
$E_n$ be the event that $\mathbf 1_{B_j}(M)=\mathbf 1_{B_j}(M')$
for all $b\le j<n$. Write $v_n=\mathbb P(E_n)$. We claim
\begin{equation}\label{eq:ex-decay}
      v_n-v_{n+1}\ \ge\ \delta_n(v_n/4-2^{-n}).
\end{equation}
Condition on all of $s$, all bits of $r$ except $r(n)$, and the rows
of $z$ in $I_n$. This determines $E_n$ and $p=p_n(M)$.
The rows of $z$ in the next block are still independent and fair. For the two choices of
$\epsilon_n(r)$, the conditional probabilities of $M\in B_n$ are
\[
     p+\delta_n p(1-p)\quad\text{and}\quad p-\delta_n p(1-p),
\]
by integrating \eqref{eq:ex-bias} on $B_n$. The conditional probability
of $M'\in B_n$ is the same for both choices. The probability of
disagreement of two indicators is at least the absolute difference of
their expectations, regardless of the coupling. Averaging over the two
signs and applying the triangle inequality thus gives conditional
disagreement probability at least $\delta_n p(1-p)$. Consequently
\[
  v_n-v_{n+1}
   \ge \delta_n\mathbb E[\mathbf 1_{E_n}p(1-p)]
   \ge \delta_n\big(v_n/4-\mathbb E[(p-\tfrac12)^2]\big).
\]
Equations \eqref{eq:ex-average} and \eqref{eq:ex-tests} yield
\eqref{eq:ex-decay}. A positive limit of $v_n$ would force the sum of
its successive drops to diverge. Thus $v_n\to0$ and, taking the union
over $b$, almost surely the indicators disagree infinitely often.

By \eqref{eq:ex-average}, \eqref{eq:ex-tests} and Borel--Cantelli,
$\mathbf 1_{B_n}(M)=\mathbf 1_{U_n}(g(M))$ for all large $n$ almost
surely, and likewise for $M'$. Hence $\mathbb P(g(M)=g(M'))=0$.
Fubini's theorem gives (iii) of Lemma~\ref{lem:change-mark}, since
conditional on $z$ these are independent samples from the same law.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:exclusion}]
In both cases Lemma~\ref{lem:change-mark} excludes $g$. The reduction in
Section~\ref{sec:ex-atoms} excludes $f$, completing the induction.
Taking $D$ to be all rows and intersecting the cones for the given
sequence of maps proves the theorem.
\end{proof}
\section{Computing a Borel function with a mark}\label{sec:compile}

We now choose the row order so that every mark at $x$ supplies enough
information to evaluate a given Borel function at $x$. In this section
the function need not be invariant.

\begin{theorem}\label{thm:compile}
For every Borel $h\colon\C\to\C$ there is a well-order $\prec$ of
$\N$ such that for all sufficiently high $x$,
\[
             z\in\Marks_\prec(x)\quad\Longrightarrow\quad
             h(x)\leq_T x\join z .
\]
\end{theorem}

The reason for using a well-order of rows is that a new row lets us
decide a countable union of previously decided predicates. A positive
answer to the union already has a finite witness. To recognize a
negative answer we use the fact that the next row is the least
possible one. We can do this at the cost of an open exceptional set
of arbitrarily small measure in each section.

Fix a closed $K\subseteq\C^2$ and write
\[
 S_K=\{(x,z):K_x\ne\varnothing,\ z=\min_\prec K_x\}.
\]
For an initial segment $D$ of $\prec$, the information available
on $D$ is the point
$\pi_D(x,z)=(x,(z_j)_{j\in D})$ of the corresponding product space.
Fix increasing finite clopen partitions of this space obtained by
reading more and more bits, separating points and generating its
topology. Denote the cell of a point $p$ at stage $n$ by $C_n(p)$.
For $S\subseteq S_K$, a predicate $P(x)$ is \emph{decided on $S$ using
$D$} if at each point of $S$ its truth value is constant on $S$
in some neighborhood in this information. Equivalently, its indicator
is a continuous function of $\pi_D(x,z)$ on $\pi_D(S)$.
It is \emph{positively decided} if only the true instances need such
neighborhoods. Call an open $V\subseteq\C^2$ \emph{small at level $k$}
if $\mu(V_x)\leq 2^{-k}$ for every $x$.

\begin{lemma}[One more row]\label{lem:upgrade}
Let $D=\{j:j\prec i\}$, and suppose $P$ is positively decided on
$S\subseteq S_K$ using $D$. For each $k$ there is an open set $V$
small at level $k$ such that $P$ is decided on $S\setminus V$ using
$D\cup\{i\}$.
\end{lemma}

\begin{proof}
Let $p=\pi_D(x,z)$. Call stage $n$ evidence at $p$ if $C_n(p)$
contains no projection of a point $(x',z')\in S$ with $P(x')$ false.
For points of $S$, evidence occurs at some stage exactly when $P(x)$
holds. The first such stage, when it exists, is determined by the
corresponding cell.

Consider the compact relation
\[
 J=\{(\pi_D(x,z),z_i):(x,z)\in K\}.
\]
At a point of $S_K$, the row $z_i$ is the lexicographically least
member of $J_p$. For each stage $n$ let $\alpha_n(p)$ be the least
length-$k$ prefix of a row in $J_q$ for any $q\in C_n(p)$, leaving it
undefined if there is no such row. This is a function of the cell.
At our point,
\begin{equation}\label{eq:prefix-stable}
      \alpha_n(p)=z_i\restr k\qquad\text{for all sufficiently large }n.
\end{equation}
Indeed, the projection of the part of $J$ having any smaller length-$k$
prefix is compact and misses $p$. The actual row is available at every
stage.

Let $V$ consist of those $(x,z)$ for which there is a first evidence
stage $n$ at $p$, the prefix $\alpha_n(p)$ is defined, and
$z_i\restr k=\alpha_n(p)$. This set is open, since for each fixed $n$
the conditions use a clopen cell and finitely many bits of row $i$.
With $x$ and the rows of $D$ fixed, at most one length-$k$ prefix of
the fresh row is forbidden. Independence gives $\mu(V_x)\leq 2^{-k}$.

Positive decisions persist on $S\setminus V$. At a false point there,
choose $n$ satisfying~\eqref{eq:prefix-stable} and fix both $C_n(p)$
and $z_i\restr k$. At any point of $S$ with this information there
has been no evidence through stage $n$. At every later stage the
least available prefix is still the one fixed, since the cells shrink
and the new point's own row supplies that prefix. If evidence ever
appeared, the point would belong to $V$. Thus this neighborhood
certifies a negative answer on $S\setminus V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compile}]
For each Borel predicate $P$ there is a countable ordinal $\alpha(P)$
with the following property. In any well-order of the rows, if an
initial segment $D$ has order type at least $\alpha(P)$, then for
every closed $K$ and every $k$ one can decide $P$ on $S_K\setminus V$
using $D$, for some open $V$ small at level $k$.

Clopen predicates have bound zero and complements preserve the bound.
Suppose $P=\bigcup_j P_j$ and bounds are available for the $P_j$.
Put $\beta=\sup_j\alpha(P_j)$ and use the bound $\beta+1$.
Let $i$ be the row at position $\beta$ in $D$, numbering from zero.
For each $j$, decide $P_j$ using the predecessors of $i$ outside
an open set small at level $k+j+2$. The union of these exceptions
is small at level $k+1$. On what remains of $S_K$, the union $P$ is
positively decided using the predecessors of $i$. Apply
Lemma~\ref{lem:upgrade} at level $k+1$ and combine the exceptions.
This proves the assertion by Borel induction.

Choose one well-order long enough for every predicate $h(x)(j)=1$.
For each $K^e$ from Section~\ref{sec:marks} and each $k$, combine the
exceptional sets for these predicates, using levels $k+j+1$. The
result is an open $V^{e,k}$ small at level $k$, outside which
$(x,z)\mapsto h(x)$ is continuous on $S_{K^e}\setminus V^{e,k}$
in the full information. Take a cone above the codes for all these
open sets and all these partial continuous maps, jointly. If $x$ is
in this cone and $z\in\Marks_\prec(x)$, choose $e$ witnessing the mark.
Since $z\in\MLR^x$, it misses $(V^{e,k})_x$ for some $k$. Use a
code for the corresponding partial continuous map to compute $h(x)$
from $x\join z$. The integers $e,k$ may be built into the reduction.
\end{proof}

\begin{remark}
For example, the coordinate predicates for the Turing jump $x'$ are
open, so one row suffices for the decision step. A convergence
witness gives the positive answer. To certify divergence outside
the exceptional set, one checks that the least possible prefix of the
row agrees with the observed prefix before any convergence witness
has appeared. The proof handles a countable
union at any Borel rank by the same argument with all earlier rows
available.
\end{remark}

\section{A fixed point for simultaneous reports}\label{sec:survey}

Theorem~\ref{thm:compile} allows a computation from $x\join z$,
with an index that can depend on both $x$ and $z$. To separate these
two sources of information, we first replace computations by estimates
of the probabilities of finite computations. The estimates will
themselves be encoded in the oracle used for the computation. This is
the reason for a fixed point.

\begin{lemma}[Reports]\label{lem:reports}
Suppose that $\F$ is steady. There are a well-order $\prec$ of $\N$,
a closed $W\subseteq\C$, relatively open sets
$U_{i,t}\subseteq W\times\C$ for $i\in\N$, $t\in\bits$, and continuous
functions $p_{i,\sigma}\colon W\to[0,1]$ for $\sigma\in\seq$ with
the following properties.
\begin{enumerate}
\item For every $w\in W$,
\[
  2p_{i,\sigma}(w)=p_{i,\sigma 0}(w)+p_{i,\sigma 1}(w).
\]
\item If $(w,z)\in U_{i,t}$, then $|p_{i,z\restr n}(w)-t|<1/8$
for all sufficiently large $n$.
\item Call $(w,z)$ \emph{successful} if $w\in W$ and some $y$ with
$\deg_T y=\F(w)$ satisfies $(w,z)\in U_{i,y(i)}$ for every $i$.
Cofinally many $w$ admit a $z\in\Marks_\prec(w)$ with $(w,z)$ successful.
\end{enumerate}
\end{lemma}

We say that $y$ is \emph{reported} at $(w,z)$ when the open conditions
in (iii) hold, whether or not $y$ has the desired degree. Condition
(ii) makes this $y$ unique if it exists. It is essential that (ii)
holds at every point of the open set. A null exceptional set depending
on $w$ would not suffice for the coding argument of the next section.

\subsection{Coding a point of the cube}
Let $Q=[0,1]^{\N}$ with the product topology. We will index its
coordinates more specifically below. We want an oracle from which
the coordinates can be approximated and whose finite prefixes vary
continuously with $p$ for almost every choice of an auxiliary real $r$.
Ordinary binary expansions have discontinuities at fixed dyadic values.
We move the comparison thresholds by the binary value $u(r)$ of $r$.
Fix a computable enumeration $(a_j)$ of the rationals.
For $p\in Q$, form a binary array and a real
\[
  t(p,r)(k,j)=\mathbf 1_{\{p_k-u(r)<a_j\}},
  \qquad
  \sig(b,p,r)=b\join(r\join t(p,r)).
\]
Call $r$ regular for $p$ if none of the comparisons is an equality.
For each $p$ almost all $r$ are regular. At every such $r$, if
$(b_\ell,p^\ell)\to(b,p)$, then
$\sig(b_\ell,p^\ell,r)\to\sig(b,p,r)$, by checking each bit.

For $w=b\join(r\join t)$ say that $w$ \emph{denotes} $p$ when
\[
 \begin{split}
    t(k,j)=1&\ \Longrightarrow\ p_k-u(r)\leq a_j,\\
    t(k,j)=0&\ \Longrightarrow\ p_k-u(r)\geq a_j .
 \end{split}
\]
This relation is closed, and density of the rationals makes $p$ unique.
Consequently the domain of names is compact and the decoding map
$w\mapsto p(w)$ is continuous there. Computationally one can find
arbitrarily short rational brackets for each $p_k-u(r)$ and add
$u(r)$. Thus any signal uniformly computes rational approximations to
the coordinates of $p$. Conversely, such approximations together with
$b,r$ compute $\sig(b,p,r)$ whenever $r$ is regular, since every
comparison then terminates. In particular for regular $r,s$,
\begin{equation}\label{eq:switch}
    \sig(b,p,r)\join s\ \equiv_T\ \sig(b,p,s)\join r.
\end{equation}

\begin{lemma}\label{lem:signal}
For every sufficiently high $b$ and every $p\in Q$, there is a degree
$\mathbf d$ such that $\F(\sig(b,p,r))=\mathbf d$ for almost every $r$.
\end{lemma}
\begin{proof}
Take $b$ above the base of steadiness. Each signal computes $b$.
Thus, for fixed $p$ and every $r$, adjoining almost any $s$ leaves
the output degree at the signal unchanged. Apply Fubini to this
Borel condition and also interchange $r$ and $s$. By~\eqref{eq:switch}
the output degrees at the two signals agree for almost every pair
$(r,s)$. Fixing a suitable $s$ gives the conclusion.
\end{proof}

\subsection{Finite computations and the fixed point}
Let $d=(e,\tau)$ range over indices for Turing functionals and
finite binary strings in pairs, and let $\mu_\tau$ be fair measure
conditioned on $[\tau]$. Index the coordinates of $Q$ by triples
$(d,i,\sigma)$, with $i\in\N$ and $\sigma\in\seq$. For $t\in\bits$ put
\begin{equation}\label{eq:testbit}
 B^t_{d,i,j}(b,p,z)
  =\mu_\tau\{r:\Phi_e^{\,\sig(b,p,r)\join z}(i)
               \text{ returns }t\text{ by stage }j\}.
\end{equation}
Here the stage-$j$ test runs for at most $j$ steps and requires every
query to each of the two joined reals to be below $j$. Thus the test
depends only on the first $j$ bits of each. The functions in
\eqref{eq:testbit} increase in $j$, and the two bit probabilities
sum to at most one. Each is continuous in $(b,p,z)$. Indeed, along
a convergent sequence the indicator converges for every $r$ regular
for the limiting $p$. This is a conull set also for $\mu_\tau$, so
bounded convergence applies.

Call $p$ a \emph{solution at $b$} if each array
$(p_{d,i,\sigma})_{\sigma\in\seq}$ satisfies the martingale identity
in Lemma~\ref{lem:reports}(i) and for all $d,i,z$ and $j\leq n$,
\begin{equation}\label{eq:fits}
 B^1_{d,i,j}(b,p,z)\ \leq\ p_{d,i,z\restr n}\
       \leq\ 1-B^0_{d,i,j}(b,p,z).
\end{equation}
The relation between $b$ and $p$ is closed.

\begin{lemma}\label{lem:solution}
Every $b$ has a solution.
\end{lemma}
\begin{proof}
Fix a stage $l$ and define $A_l\colon Q\to Q$ by
\[
 (A_l p)_{d,i,\sigma}
    =2^{|\sigma|}\int_{[\sigma]} B^1_{d,i,l}(b,p,z)\,d\mu(z).
\]
This is continuous coordinate by coordinate. A continuous self-map
of $Q$ has a fixed point. Indeed, hold the coordinates after the
first $m$ at zero and use Brouwer's theorem on the first $m$
coordinates of the map. A convergent subsequence of these approximate
fixed points, with $m\to\infty$, gives a fixed point by continuity.

Let $p^l=A_l p^l$. The averaging formula gives the martingale identity
at every node. If $j\leq l$ and $j\leq n$, the stage-$j$ probabilities
are constant on $[z\restr n]$ as functions of the last argument.
Throughout that cylinder the stage-$l$ probability for bit one lies
between the stage-$j$ lower and upper bounds in~\eqref{eq:fits}.
Averaging proves~\eqref{eq:fits} for $p^l$ and these $j,n$.
Take a convergent subsequence as $l\to\infty$. Each fixed condition
holds eventually along the subsequence and is closed, so the limit
is a solution.
\end{proof}

\subsection{Successful reports on a cofinal set}

\begin{proof}[Proof of Lemma~\ref{lem:reports}]
Choose $\prec$ by Theorem~\ref{thm:compile} for $h=H$. Let $W$ consist
of all $w=b\join(r\join t)$ denoting a solution $p$ at $b$. This
is compact, by closedness of the two relations and compactness of
$Q$. Write $b(w)$ for the first component. For each $d$, define
\[
 \begin{split}
 p^d_{i,\sigma}(w)&=p(w)_{d,i,\sigma},\\
 U^d_{i,t}&=\{(w,z)\in W\times\C:
             (\exists j)\ B^t_{d,i,j}(b(w),p(w),z)>7/8\}.
 \end{split}
\]
The functions are continuous and the sets are relatively open.
The martingale identity holds by definition, and~\eqref{eq:fits}
gives (ii) as soon as $n$ reaches a witnessing $j$. It remains to
find a single $d$ for (iii).

Start above an arbitrary cone base. Choose $b$ above this base and
the bases in Theorem~\ref{thm:compile} and Lemma~\ref{lem:signal}.
Also require $b$ to compute a code for the fixed closed relation on
names of solutions described below. Fix $z\in\Marks_\prec(b)$.
We can choose a solution $p$ at $b$ so that
\begin{equation}\label{eq:rand-signal}
             z\in\MLR^{\sig(b,p,r)}\quad\text{for almost every }r.
\end{equation}
To see this, represent $p$ by a real $c$ whose rows give binary
expansions of its coordinates. The map $c\mapsto p$ is a continuous
surjection. The pairs $(b,c)$ representing solutions form a fixed closed
set by continuity and the closedness of the solution relation.
By Lemmas~\ref{lem:solution} and~\ref{lem:basis} we can find such a
$c$ with $z\in\MLR^{b\join c}$. By~\eqref{eq:vl}, adjoining almost
any $r$ to $b\join c$ preserves this randomness. For regular $r$
the signal is computable in $b\join c\join r$, proving
\eqref{eq:rand-signal}.

Write $w_r=\sig(b,p,r)$. Since $b\leq_T w_r$, for almost all $r$
we have $z\in\Marks_\prec(w_r)$ by~\eqref{eq:liftmark}, and hence
$H(w_r)\leq_T w_r\join z$. At the same time $\F(w_r)$ almost surely
equals a single degree $\mathbf d$ by Lemma~\ref{lem:signal}. There
are only countably many reals in this degree and countably many
indices. Thus there are $y$ of degree $\mathbf d$ and an index $e$
such that
\[
        \mu\{s:\Phi_e^{\,w_s\join z}=y\}>0 .
\]
The event is Borel. Choose a cylinder $[\tau]$ on which its relative
measure exceeds $7/8$. For $d=(e,\tau)$ and each $i$, the stage-$j$
probabilities of the answer $y(i)$ therefore eventually exceed $7/8$.
All the signals $w_r$ denote the same solution $p$ at the same $b$.
Consequently $(w_r,z)\in U^d_{i,y(i)}$ for every $r$ and every $i$.
Take any $r$ satisfying both the mark condition and $\F(w_r)=\mathbf d$.

We have found such a $w_r$ above an arbitrary base, allowing $d$ to
vary. Since there are countably many $d$, one fixed $d$ works
cofinally. Suppress its superscript to obtain the lemma.
\end{proof}

\section{Capturing the output degree}\label{sec:capture}

\begin{theorem}[Capture]\label{thm:capture}
Suppose that $\F$ is steady. There are a well-order $\prec$ of $\N$ and a
sequence of Borel maps $f_j\colon\C\to\C$ such that, on a cone of $x$,
\[
  (\exists z\in\Marks_{\prec}(x))(\exists j)\quad
       \F(x)=\deg_T f_j(z).
\]
\end{theorem}

We first address a uniformity issue. A report in Lemma~\ref{lem:reports}
uses two reals, a code and a mark. We want countably many ways of reading
the answer from the mark alone. We will vary the code continuously with
an auxiliary random real $r$. The key is to arrange that any answer
reported for a positive measure of $r$'s already occurs at a finite stage
of the coding construction. The exceptional null set of marks must be
independent of the input $x$.

\subsection{From reports to weakly continuous functions}

Use $W$, $U_{i,t}$ and $p_{i,\sigma}$ from Lemma~\ref{lem:reports}.
For $w\in W$ put
\[
  q_i(w,z)=\limsup_{n\to\infty} p_{i,z\restr n}(w).
\]
These functions are Borel and take values in $[0,1]$. Set $\rho=7/8$.
At \emph{every} pair $(w,z)\in U_{i,t}$ we have
\begin{equation}\label{eq:cap-score}
   1-|q_i(w,z)-t|\geq\rho.
\end{equation}
For fixed $w$ the bounded martingale defining $q_i$ converges almost
everywhere. Integrating over a cylinder and using the martingale identity
therefore gives
\[
  \int_{[\sigma]} q_i(w,z)\,d\mu(z)
       =2^{-|\sigma|}p_{i,\sigma}(w).
\]
Consequently $w\mapsto q_i(w,\cdot)$ is weakly continuous in $L^2(\mu)$.
Indeed, the integrals against cylinder indicators are continuous, their
linear span is dense, and the $L^2$ norms are at most one.

Fix a continuous $g\colon\C\to W$. Write $Q_i(v,z)=q_i(g(v),z)$.
We need the following averaging consequence of weak continuity.

\begin{lemma}\label{lem:cap-average}
If $v_d\to v$ in $\C$, then for any $m\in\N$ and $\delta,\varepsilon>0$
there is a finitely supported probability distribution $D$ on $\N$ with
dyadic rational weights such that, outside a Borel set of $z$'s of
measure less than $\varepsilon$,
\[
  \left|\sum_d D(d) Q_i(v_d,z)-Q_i(v,z)\right|\leq\delta
       \qquad(i<m).
\]
\end{lemma}

\begin{proof}
In $L^2(\mu)^m$ the vectors
$u_d=(Q_i(v_d,\cdot)-Q_i(v,\cdot))_{i<m}$ converge weakly to zero
and have squared norm at most $m$. Fix a power of two $N$ and $\eta>0$
with $m/N+\eta<\varepsilon\delta^2$. Choose $N$ indices in increasing order
so that for distinct chosen indices the corresponding inner products have
absolute value less than $\eta$. At each step there are only finitely
many conditions, all eventually satisfied by weak convergence.
The average of these vectors has squared norm at most $m/N+\eta$.
The uniform distribution on the chosen indices now works by Markov's
inequality applied to the sum of the squared coordinate differences.
\end{proof}

\subsection{Coding with two successive averages}

\begin{lemma}[Reading reports]\label{lem:cap-reading}
For every such $g$ there are a continuous $c\colon\C\times\C\to\C$,
a countable family of Borel maps $f_j\colon\C\to\C$, and a conull
Borel set $Z\subseteq\C$ with the following properties.
We have $x\join r\leq_\T c(x,r)$ for all $x,r$ and
on a cone of $x$ we have $c(x,r)\equiv_\T x\join r$ for every $r$.
For every $z\in Z$ and all $x,y\in\C$,
\begin{equation}\label{eq:cap-reading}
  \mu\{r:(\forall i)\ (g(c(x,r)),z)\in U_{i,y(i)}\}>0
       \quad\Longrightarrow\quad (\exists j)\ f_j(z)=y .
\end{equation}
\end{lemma}

\begin{proof}
View a real as an array using a computable pairing
$\langle n,k\rangle\geq\max\{n,k\}$. A node $s$ of length $n$ is a
sequence of $n$ pairs $(b,d)$, where $b\in\bits^2$ and $d\in\N$.
Let $v_s$ be the array having a single one in each row $j<n$, in the
column coding $s(j)$, and zeros elsewhere. Use a computable bijection
of $\bits^2\times\N$ with $\N$ for the column numbers.
For each fixed $s,b$,
\[
    v_{s^\frown(b,d)}\longrightarrow v_s
       \qquad(d\to\infty).
\]
Our family of maps consists of the rounded answers at \emph{all} nodes,
\[
    f_s(z)(i)=\mathbf{1}_{\{Q_i(v_s,z)\geq 1/2\}}.
\]
For a finite set of nodes say that a length $h$ \emph{separates} their
answers at $z$ if any two answers agreeing on the first $h$ bits are
equal. For each $z$ this holds for all sufficiently large $h$. Thus,
given any positive error tolerance, one length suffices outside a Borel
set of measure smaller than the tolerance.

\smallskip
\noindent\emph{The choices at a node.}
Put $\beta_n=2^{-n}/8$. Assign lengths $m_s\geq |s|$ recursively, starting
with $m_{\varnothing}=0$. For each $s$ of length $n$ and each $b$ we make
the following four choices, in order. Write $s_d=s^\frown(b,d)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item Choose a dyadic distribution $D_0$ as in
Lemma~\ref{lem:cap-average} for $v_{s_d}\to v_s$, with
$m=m_s$ and $\delta=\beta_{n+1}$.
\item Choose $h\geq m_s$ separating the answers at $s$ and at
all $s_d$ with $d\in\operatorname{supp} D_0$.
\item Choose a second dyadic distribution $D_1$ by the same lemma,
now with $m=h$ and the same $\delta$.
\item Choose $M\geq\max\{h,n+1\}$ separating the answers at $s$ and
at all $s_d$ with $d$ in either support. Set $m_{s_d}=M$ for all $d$.
\end{enumerate}
Each of the four requirements allows a Borel exceptional set of
arbitrarily small measure. Use positive tolerances summable over all
requirements, nodes and $b$'s. By Borel--Cantelli there is a conull
Borel set $Z$ such that for each $z\in Z$ all four requirements hold at
every node of length at least some $n_0(z)$ and for every $b$.

\smallskip
\noindent\emph{The code.}
Write $r_j$ for row $j$ of $r$, reserving $r(j)$ for the ordinary
$j$th bit of the real. Start with $\tau_0=\varnothing$. At stage $n$ take
$s=\tau_n$ and $b=(x(n),r(n))$. Both are determined by $x$ and the rows
$r_0,\ldots,r_n$. Use the first bit of the fresh row $r_{n+1}$ to
choose $a\in\bits$ and a finite number of subsequent bits to sample
$d\in\operatorname{supp}D_a$ with law $D_a$ for this $s,b$. Put $\tau_{n+1}=s_d$. Define
\[
    c(x,r)=\lim_{n\to\infty}v_{\tau_n}.
\]
Each step depends continuously on $(x,r)$, and the first $n$ bits of
the limit already agree with $v_{\tau_n}$. Thus $c$ is continuous.
Searching each row for its unique one recovers $x(n)$ and $r(n)$.
Conversely, as soon as $x$ computes a code for the continuous map $c$,
we have $c(x,r)\leq_\T x\join r$ for every $r$.

\smallskip
\noindent\emph{Propagating agreement.}
Fix $z\in Z$, $x,y\in\C$, and let $P$ be the Borel event in
\eqref{eq:cap-reading}. For each history $u=(r_0,\ldots,r_n)$ let
$P_n(u)$ be the probability of $P$ obtained by filling in the remaining
rows independently with fair bits. These section probabilities are
defined for every history, and
\[
     P_n(u)=\int P_{n+1}(u,r_{n+1})\,d\mu(r_{n+1})
\]
by Fubini. The history $u$ determines $s=\tau_n$ and $b=(x(n),r(n))$. For each $i$ put
\[
    A_i(s)=1-|Q_i(v_s,z)-y(i)|+\beta_{|s|}.
\]
We claim that for every history of level $n\geq n_0(z)$,
\begin{equation}\label{eq:cap-propagate}
    \rho P_n(u)\leq A_i(s)\qquad(i<m_s).
\end{equation}
Indeed, $q\mapsto 1-|q-y(i)|$ is affine on $[0,1]$ with slope $\pm1$.
For $i<m_s$ both averages at $s,b$ therefore satisfy
\begin{equation}\label{eq:cap-step}
    \sum_d D_a(d) A_i(s_d)\leq A_i(s),
\end{equation}
since $\beta_{n+1}+\beta_{n+1}=\beta_n$. The lengths $m_s$ do not
decrease down a branch. Hence the expectation of $A_i(\tau_k)$ over
the remaining rows is at most $A_i(s)$ for each $k\geq n$. On every
extension in $P$, relative openness of $U_{i,y(i)}$ and continuity of
$g$ give $(g(v_{\tau_k}),z)\in U_{i,y(i)}$ for all sufficiently large $k$.
By \eqref{eq:cap-score}, $\liminf_k A_i(\tau_k)\geq\rho$ there. The
scores are nonnegative, so Fatou's lemma proves \eqref{eq:cap-propagate}.
In particular,
\begin{equation}\label{eq:cap-prefix}
     P_n(u)>\rho\quad\Longrightarrow\quad
       f_s(z)\restr m_s=y\restr m_s,
\end{equation}
because $\rho^2-1/8>1/2$.

\smallskip
\noindent\emph{Stabilizing the entire answer.}
Suppose $P_n(u)>15/16$ and $n\geq n_0(z)$. Conditional on either value
$a$ of the first bit of the next row, the mean of $P_{n+1}$ is
strictly greater than $7/8=\rho$. Indeed, the two means average to
$P_n(u)$ and each is at most one. For $i<h$ use the half with $a=1$.
On this half \eqref{eq:cap-step} still holds for $i<h$ by choice
of $D_1$, and \eqref{eq:cap-propagate} applies at every child since
$m_{s_d}=M\geq h$. Thus
\[
   A_i(s)\geq \sum_d D_1(d)A_i(s_d)
      \geq \rho\,\mathbb{E}[P_{n+1}\mid u,a=1]>\rho^2 .
\]
It follows that $f_s(z)$ agrees with $y$ through the first $h$ bits.

On the half with $a=0$ there is an extension by one row with
$P_{n+1}>\rho$. Its answer agrees with $y$ through the first $M$ bits
by \eqref{eq:cap-prefix}. Separation at length $h$ now identifies
this entire answer with $f_s(z)$. Separation at length $M$ identifies
it in turn with the answer at \emph{every} one-row extension having
$P_{n+1}>\rho$, whichever half was used. This is why we chose two
distributions. The second controls the parent up to the length needed
to distinguish the children of the first.

If $\mu(P)>0$, some history of level $n\geq n_0(z)$ has
$P_n>15/16$. For example, take a cylinder on which the relative measure
of $P$ exceeds $15/16$ and average over sufficiently many initial rows
to determine that cylinder. The averaging identity allows us to extend
this history to arbitrarily large levels while keeping the probability
above $15/16$ at every step. The entire answer stays fixed along these
extensions, and by \eqref{eq:cap-prefix} it agrees with $y$ on prefixes
of unbounded length. Thus the answer at the original node is $y$.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Fixing the mark and the reported real}

\begin{proof}[Proof of Theorem~\ref{thm:capture}]
The successful pairs $(w,z)$ of Lemma~\ref{lem:reports} form a Borel
relation. Indeed, in searching for a reported $y$ of degree $\F(w)$
one need only consider the countably many partial computable functionals
applied to $H(w)$, testing totality, degree equality and the report
conditions. Apply Lemma~\ref{lem:selection} to this relation and the
order $\prec$ from Lemma~\ref{lem:reports}. We obtain a continuous
$g\colon\C\to W$ and a closed $K\subseteq\C\times\C$ such that, on a cone
of $v$, $g(v)\equiv_\T v$ and the $<_{\prec}$-least point $z$ of $K_v$
belongs to $\MLR^v$ and makes $(g(v),z)$ successful.

Take $c$, $(f_j)$ and $Z$ from Lemma~\ref{lem:cap-reading} for this $g$.
Apply Lemma~\ref{lem:freeze} to the closed set
\[
    J=\{(x,r,z):(c(x,r),z)\in K\}.
\]
For all sufficiently high $x$ and \emph{every} $r$, the section
$K_{c(x,r)}$ has a least point random relative to $x\join r$, since
$x\join r\leq_\T c(x,r)$. Thus, on a cone of $x$, there is a single
$z\in\Marks_{\prec}(x)$ which is this least point for a positive
measure of $r$'s. By Lemma~\ref{lem:avoid} we may take the cone high
enough that all such marks lie in $Z$.

On a further cone, for almost every $r$, we have
\[
  \F(g(c(x,r)))=\F(c(x,r))=\F(x\join r)=\F(x)
\]
by the degree properties of $g$ and $c$ and by steadiness.
Consequently, for a positive measure of $r$'s some real of degree
$\F(x)$ is reported at $(g(c(x,r)),z)$. A Turing degree is countable,
so one fixed $y$ of that degree is reported on a positive-measure set.
Now \eqref{eq:cap-reading} gives $y=f_j(z)$ for some $j$, as required.
\end{proof}
\section{Proof of Borel Part I}\label{sec:finish}

The order of the quantifiers in the exclusion and capture theorems is
crucial. Capture chooses a single well-order and a single countable
family of Borel functions that work throughout a cone. Exclusion allows
its cone to depend on both choices.

\begin{proof}[Proof of Theorem~\ref{thm:steady}]
Suppose $\F$ is steady and constant on no cone. Apply
Theorem~\ref{thm:capture} first, obtaining an order $\prec$ and a
sequence $(f_j)$. Apply Theorem~\ref{thm:exclusion} to this order
and sequence. For any $x$ above both cone bases, the first theorem
gives a mark $z$ and an index $j$ with $\deg_T f_j(z)=\F(x)$, while
the second rules out this equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If there is no cone on which $H$ computes its input, Theorem~\ref{thm:local}
gives steadiness and Theorem~\ref{thm:steady} gives constancy in degree
on a cone. The alternatives are mutually exclusive. If both held,
choose $x$ computing both bases and the jump $c'$ of a
representative of the constant degree. We would have
$c'\leq_T x\leq_T H(x)\equiv_T c$, a contradiction.
\end{proof}

\section{The Lean formalization}\label{sec:lean}

The Lean~4 development formalizes the argument inside arbitrary
models of first-order set theory and uses completeness to obtain a
finite derivation from ZFC.
The repository for the formalization is
\begin{center}
\small\url{https://github.com/Keshav-Srinivasan-mathematician/borel-martin}
\end{center}

\Needspace{15\baselineskip}
\subsection{The sentence and its interpretation}
Let $B$ be the sentence expressing the dichotomy in the language
of equality and membership. Its full name in Lean is
\begin{center}
\code{Reference.Models.Fixed.InternalBorel.Syntax.BorelClaim}.
\end{center}
The file \code{sentences.fo} gives
named abbreviations for its constituent formulas. One can read it
starting at \code{Borel()} and tracing the definitions of
\code{Invariant}, \code{BorelMap} and \code{Reduces}.

The variables for $\omega$, a pairing function, Cantor space, Baire
space and the set of degrees are constrained by formulas specifying
these objects. Functions are sets of ordered pairs. The definition of
$x\leq_T y$ requires $x$ to belong to every collection of partial
functions on $\omega$ containing the oracle $y$ and the initial
functions and closed under pairing, composition, primitive recursion
and minimization. A subset of Cantor space is Borel if it belongs to
every $\sigma$-algebra containing the open sets. Borel measurability
is expressed by inverse images. The conclusion of $B$ is the disjunction
in Theorem~\ref{thm:main}, with a separate existential quantifier for
the base in each alternative.

Several other statements help check this encoding.
The file \code{CheckZFCExact.lean} treats existence and uniqueness of
the parameters and mutual exclusivity of the alternatives.
The equivalence with the formulation for functions on degrees admitting
a Borel lift is proved over $\ZF$ in \code{CheckZFCDegrees.lean}.
A second formulation uses finite lists of oracle instructions and
requires Borel preimages only for the coordinate tests $H(x)(i)=0$.
Its equivalence with $B$ is proved over $\ZF+\DC$ in
\code{CheckZFCPrograms.lean}.

\subsection{From arbitrary structures to a derivation}
The proof works with a membership structure $M$ satisfying the indicated
first-order axioms. A predicate on the carrier defined in Lean need
not determine a set in $M$. The development therefore tracks definability
and proves that the requisite sets, sequences and graphs exist in $M$.
For instance, the finite lists in the program formulation have lengths
in $\omega^M$, even if this order is externally ill-founded. Strategies,
plays and the countable sequences used in Borel induction are likewise
internal. The comparison with mathlib's Turing reducibility in
\code{ZFCMathlib.lean} uses a standard-$\omega$ hypothesis. That
hypothesis is absent from the derivation of $B$.

Write $\BD$ for Borel determinacy for alternating natural-number moves
and $\DC$ for dependent choice. The declaration \code{InternalBorel.factors}
establishes both derivability assertions
\[
    \ZFC\vdash\BD\land\DC,\qquad
    \ZF+\BD+\DC\vdash B .
\]
In particular, Borel determinacy is proved within the first stage.
The proof in \code{ZFCGames.lean} lifts strategies through coverings of
games, using inverse limits in the countable union step. The second
stage includes the mathematics of Sections~\ref{sec:local}--\ref{sec:finish}.

The main declaration in \code{CheckZFCBorel.lean}, with its local
namespaces open, is
\begin{quote}\small
\begin{verbatim}
theorem zfc_derivable :
    Tableau.Derives ChoiceTest.zfc Syntax.BorelClaim :=
  Tableau.complete zfc_consequence
\end{verbatim}
\end{quote}
Here \code{zfc\_consequence} establishes semantic consequence.
In \code{ZFCTableau.lean}, the definition of \code{Tableau.Derives}
requires a finite subset of the axioms and a finite closed signed
tableau starting with those sentences marked true and the goal marked
false. The development proves soundness and completeness of this
calculus. Completeness gives the displayed syntactic assertion, with
no assumption that a model of ZFC exists. The presentation using
Separation and Collection and the one using functional Replacement
are related in \code{ZFEquivalence.lean} and
\code{CheckZFCReplacement.lean}. Both give derivations of $B$.
The project also supplies Lean proof terms establishing that
the executable certificate checkers accept some finite scripts for
the specified sentences. It does not contain an expanded list
of the individual tableau steps.

\Needspace{21\baselineskip}
\subsection{Correspondence with the proof}
The following declarations locate the main steps. Names in the right
column are relative to \code{Reference.Models.Fixed.BorelProof}.
File names omit the extension \code{.lean}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lll@{}}
\toprule
Result & File & Declaration\\
\midrule
Lemma~\ref{lem:translation} & \code{ZFCVoting} & \code{uniform\_translation}\\
Theorem~\ref{thm:local} & \code{ZFCLocal} & \code{local\_dichotomy}\\
Lemma~\ref{lem:selection} & \code{ZFCFrame} & \code{mark\_point}\\
Lemma~\ref{lem:freeze} & \code{ZFCFrame} & \code{freeze\_family}\\
Theorem~\ref{thm:exclusion} & \code{ZFCRows} & \code{disjoint\_rows}\\
Theorem~\ref{thm:compile} & \code{ZFCRows} & \code{MapB.compile}\\
Lemma~\ref{lem:solution} & \code{ZFCSurvey} & \code{solution\_exists}\\
Lemma~\ref{lem:reports} & \code{ZFCSurvey} & \code{cofinal\_success}\\
Lemma~\ref{lem:cap-reading} & \code{ZFCCapture} & \code{read\_reports}\\
Theorem~\ref{thm:capture} & \code{ZFCCapture} & \code{steady\_hits}\\
Theorem~\ref{thm:steady} & \code{ZFCCapture} & \code{steady\_fixed}\\
Theorem~\ref{thm:main} & \code{ZFCCapture} & \code{martin}\\
\bottomrule
\end{tabular}
\end{center}

The correspondence is at the level of the argument. For instance,
Section~\ref{sec:local} uses Walsh characters to express the
orthogonality obtained from bit flips and works with the free entries
of a unitriangular matrix. Section~\ref{sec:survey} uses Brouwer's
theorem, whereas the formal proof builds the cube fixed point theorem
from a finite coloring argument. Section~\ref{sec:capture} uses bounded
martingale convergence and weak convergence in $L^2$. The files
\code{ZFCWeak.lean} and \code{ZFCPlans.lean} instead construct a
subsequence by controlling squared norms and prove the averaging
estimates internally. In both proofs the limiting scores are bounded
Borel functions with the prescribed cylinder integrals and the pointwise
bounds on open reports.

\Needspace{10\baselineskip}
\subsection{Reproducibility}
The source contains 58 project modules and pins Lean~4.21.0 and mathlib
revision \code{308445d7985027f538e281e18df29ca16ede2ba3}.
From the project root, with Git, Elan and Python~3.10 or later installed,
the Lake procedure is
\begin{quote}\small
\begin{verbatim}
lake update
lake exe cache get
lake build
python3 verify.py --lake-replay
\end{verbatim}
\end{quote}
The replay script checks the safe project declarations against the
external imports and audits their transitive axiom dependencies. It
permits only \code{propext}, \code{Classical.choice} and
\code{Quot.sound} in the Lean metatheory. Choice in the object theory
is an explicit first-order sentence. The script also regenerates the
exported formulas. Independently of Lean, \code{tools/check\_spec.py}
expands the named formulas and compares them byte for byte with the
exports, and \code{tools/read\_formulas.py} checks their syntax and
closure. The formulas for the fixed axioms are supplemented by the
first-order schemas defined in Lean.

The project notes acknowledge
\href{https://github.com/sven-manthe/A-formalization-of-Borel-determinacy-in-Lean}{Sven Manthe's formalization of Borel determinacy}
and the
\href{https://github.com/harfe/fixed-point-theorems-lean4}{Lean fixed point library by \texttt{harfe}}.
The first-order development proves the required results internally
and builds without importing either library.

\Needspace{32\baselineskip}

\Needspace{9\baselineskip}
\section*{AI disclosure}
GPT-6.3 Astra was used in developing the proof of the Borel version of
Martin's Conjecture Part~I and the accompanying Lean formalization.
GPT-6.3 Astra Pro was also used to organize, draft, revise, and check
the exposition and its correspondence with the Lean formalization.
The author is responsible for the mathematical content, the references,
and the decision to publish the paper and the code. The precise scope
of the formal development and its reproducibility procedures are
described in section~\ref{sec:lean}.

\end{document}